\documentclass[11pt,a4paper]{article}

\newif\ifwithsupplement
\withsupplementfalse
\newcommand{\msloc}{\ifwithsupplement Appendix~C\else the full version of this paper\fi}

\usepackage[top=2.35cm,bottom=2.35cm,left=2.55cm,right=2.55cm,headheight=22pt,headsep=14pt]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{stix2}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{pdfpages}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=accent,
  citecolor=accent!85!black,
  urlcolor=tealink!90!black,
  bookmarksnumbered=true,
  pdftitle={A computer-assisted proof of the sharp two-sample Dvoretzky-Kiefer-Wolfowitz inequality for unequal sample sizes}
]{hyperref}

\definecolor{accent}{RGB}{24,58,104}
\definecolor{muted}{RGB}{92,100,112}
\definecolor{tealink}{RGB}{18,112,102}

\titleformat{\section}{\large\bfseries\color{accent}\raggedright}{\thesection.}{0.55em}{}
\titlespacing*{\section}{0pt}{1.3em plus 0.25em minus 0.15em}{0.45em}
\titleformat{\subsection}{\normalsize\bfseries\color{accent!85!black}\raggedright}{\thesubsection}{0.55em}{}
\titlespacing*{\subsection}{0pt}{0.9em plus 0.2em minus 0.1em}{0.35em}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\lab}[1]{\textsf{#1}}
\newcommand{\supp}[1]{\hyperref[supp:#1]{#1}}
\newcommand{\archiveurl}{\url{https://github.com/whenpoem/two-sample-dkwm-unequal}}
\newcommand{\archivesha}{\texttt{13d868c822a62813\allowbreak 1be30030a45354ba\allowbreak 7e52cb1a3fd3c083\allowbreak 045aacdccd1a1fcb}}

\fancypagestyle{suppstyle}{%
  \fancyhf{}%
  \fancyhead[L]{\small\color{muted}\currentsupp}%
  \fancyhead[R]{\small\color{muted}Appendix C}%
  \fancyfoot[C]{\small\thepage}%
  }
\def\currentsupp{}
\newcommand{\suppdoc}[4]{
  \def\currentsupp{Archived manuscript #1 \ (component \lab{#3})}%
  \includepdf[pages=-,scale=0.88,offset=0 -5mm,
    pagecommand={\thispagestyle{suppstyle}},
    addtotoc={1,subsection,2,{#1 (#3): #4},supp:#1}]{supp/#2}}

\title{\bfseries\color{accent}A computer-assisted proof of the sharp two-sample\\
Dvoretzky--Kiefer--Wolfowitz inequality for unequal sample sizes}
\author{Wentao Meng}
\date{10 December 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent
Let $D_{m,n}$ be the two-sample Kolmogorov--Smirnov distance between the empirical distribution functions of independent samples of sizes $m$ and $n$ from one continuous distribution. Wei and Dudley (2012) proved that the two-sample analogue of Massart's inequality, $\PP(D_{m,n}\ge d)\le 2\exp\{-2mnd^2/(m+n)\}$ for all $d\ge0$, holds for equal sizes $m=n$ exactly when $n\ge458$; for unequal sizes they showed that it fails for $(m,n)\in\{(1,2),(1,3),(2,3)\}$, verified it by computer for $n\ge4$ and $1\le m<n\le200$, and conjectured that it holds for all other pairs. We give a computer-assisted proof of this conjecture: the inequality holds for every $1\le m<n$ with $n\ge4$ and every $d\ge0$. The parameter domain is unbounded in the smaller sample size, in the ratio $n/m$ and in the threshold, and the true margin is small: along $n=2m$ the largest ratio of the tail probability to the bound rises from $0.973$ at $m=100$ to $0.990$ at $m=1000$. The proof splits the domain into seven disjoint regions. Sizes $m\le400$ are handled by exact lattice-path counting with directed rounding, extended to every larger $n$ by a thinning transfer ($m\le80$) and by first-passage budgets in the compactified ratio $n/(m+n)$. For larger sizes, thresholds away from the centre of the distribution are handled by a change of measure along the first passage with two Bernoulli tilts of equal relative entropy, and thresholds near the centre by lower bounds for the probability that the walk stays inside the corridor, built from finitely many harmonic modes. Each region is closed by a stated lemma whose finite part is a deterministic certificate. We describe the argument, the dependencies among its 37 archived component manuscripts, and which checks were re-executed for this paper. The result was obtained with substantial assistance from large language models. Its certificates were replayed in an internal audit, and the assembly check and the rational certificates of the two large-size components were re-executed independently for this paper; the analytic derivations of most components have been checked only within the process that produced them, and the proof has not been externally refereed or formally verified.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

For a sample of size $n$ from a continuous distribution function $F$ with empirical distribution function $F_n$, the Dvoretzky--Kiefer--Wolfowitz inequality states that $\PP(\sqrt n\sup_x|F_n(x)-F(x)|>\lambda)\le Ce^{-2\lambda^2}$ for an absolute constant $C$ \cite{DKW}. Massart \cite{Massart} proved that $C=2$ is admissible, which is the smallest possible value. The two-sample problem replaces $F$ by a second empirical distribution function. Let $F_m$ and $G_n$ be the empirical distribution functions of independent samples of sizes $m$ and $n$ from one continuous distribution, and put
\[
  N=m+n,\qquad \omega=\frac{mn}{N},\qquad D_{m,n}=\sup_x|F_m(x)-G_n(x)|,\qquad T=T(d)=2\omega d^2 .
\]
The scaled statistic $\sqrt{\omega}D_{m,n}$ is the two-sample Kolmogorov--Smirnov statistic \cite{Smirnov39,Smirnov48}, and $T$ is the exponent that Massart's inequality would give at the raw threshold $d$. Wei and Dudley \cite{WD,WDarxiv} asked for which pairs $(m,n)$ the bound
\begin{equation}\label{eq:dkwm}
  \PP(D_{m,n}\ge d)\le 2e^{-T(d)}\qquad\text{for all } d\ge 0
\end{equation}
holds. The event includes equality, as in \cite{WDarxiv}. For equal sizes they proved that \eqref{eq:dkwm} holds if and only if $n\ge458$. For unequal sizes they showed that \eqref{eq:dkwm} fails for the three pairs with $1\le m<n\le3$, and found by computer search that it holds for $n\ge4$ and $1\le m<n\le200$ and for $n=2m$ with $101\le m\le300$. They conjectured that \eqref{eq:dkwm} holds for all pairs $m\le n$ apart from these $457+3=460$ exceptions. This paper proves the unequal-size part of the conjecture.

\begin{theorem}\label{thm:main}
If $1\le m<n$ and $n\ge4$, then $\PP(D_{m,n}\ge d)\le 2\exp\{-2mnd^2/(m+n)\}$ for every $d\ge0$.
\end{theorem}

Together with the equal-size theorem of Wei and Dudley, Theorem~\ref{thm:main} shows that exactly $460$ pairs $m\le n$ violate \eqref{eq:dkwm} at some threshold. The equal-size classification is due to Wei and Dudley and is not part of the present work.

\paragraph{Related work.} Several later papers treat neighbouring questions. Greene and Wellner \cite{GW} develop finite-sampling exponential bounds for the hypergeometric distribution and use them to give one-sided counterparts of the Wei--Dudley results, with emphasis on adjusted inequalities of the kind proved by Dvoretzky, Kiefer and Wolfowitz and by Massart for the one-sample statistic. Reeve \cite{Reeve} proves the one-sample one-sided inequality without restriction on the threshold, which verifies a conjecture of Birnbaum and McCarty from 1958. Cui, Li and Liu \cite{CLL} give exact one-wall and two-wall lattice recursions for the two-sample statistic with arbitrary sample sizes; they do not claim a bound of the form \eqref{eq:dkwm} for unequal sizes. Underwood and Paillusson \cite{UP} extend DKW-type bounds to two samples from different distributions, which is a different question. Classical exact computations of the two-sample distribution go back to Hodges \cite{Hodges}. We found no earlier proof of \eqref{eq:dkwm} for unequal sizes beyond the computations of Wei and Dudley; searches of arXiv and of the Hexagon repository were carried out on 10 December 2026.

\paragraph{Why the problem is delicate.} Three features make \eqref{eq:dkwm} hard to establish for all unequal pairs. First, the domain is unbounded in three directions: the smaller size $m$, the ratio $n/m$ and the threshold $T$. A finite computation can therefore settle only part of it. Second, the inequality is close to equality over a large part of the domain. The Brownian-bridge limit of $\PP(\sqrt\omega D_{m,n}\ge\sqrt{T/2})$ is $2e^{-T}-2e^{-4T}+\cdots$, so in the limit the margin at moderate and large $T$ is only the alternating correction, and at finite sizes the remaining margin comes from finite-size corrections. Section~\ref{sec:evidence} reports that along $n=2m$ the largest ratio $\PP(D_{m,n}\ge d)/(2e^{-T})$ over all thresholds increases from $0.973$ at $m=100$ and $0.980$ at $m=200$ to $0.990$ at $m=1000$. Between $m=200$ and $m=1000$ the distance from equality therefore halves while $m$ grows by a factor of five, which is consistent with a margin of order $m^{-1/2}$; at $m=15000$ a ratio of $0.9966$ already occurs among eleven sampled thresholds. A proof must therefore control every error term to within about one per cent at $m=1000$, and to within a few parts in a thousand at the size $m=15000$ where the analytic large-size argument takes over. Third, the lattice matters: for $m=n$ the statistic takes only the values $k/n$, and this coarseness is what makes \eqref{eq:dkwm} fail for every $n<458$. For unequal sizes the lattice $(\operatorname{lcm}(m,n))^{-1}\mathbb Z$ is finer, but it is coarse when $n$ is a small multiple of $m$, and the worst observed ratios occur at $n=2m$.

\paragraph{Approach.} The proof partitions the set of admissible triples $(m,n,d)$ into seven disjoint regions (Section~\ref{sec:architecture}) and closes each region with a lemma of one of three kinds. For $m\le400$ we count lattice paths exactly, with rounding directed so that every computed quantity bounds the true survival probability from below. Finitely many such computations are transferred to all larger $n$ by a thinning argument when $m\le80$ (Section~\ref{sec:finite}) and by a budget over forced prefixes of the reversed word when $81\le m\le400$ (end of Section~\ref{sec:tilt}). For larger sizes, most components bound a one-sided first-passage probability through a change of measure in which the rank word is generated by one Bernoulli law before the first passage and by another after it; the two laws are chosen with equal relative entropy to the sampling law, so that the likelihood ratio at the passage depends only on the overshoot (Section~\ref{sec:tilt}). For thresholds near the centre of the distribution the components instead bound the probability that the walk stays inside the corridor from below, so that the probability of crossing both walls is not discarded. These lower bounds come from space-time harmonic functions of the unkilled walk built from finitely many trigonometric modes and stopped when the walk leaves the corridor (Section~\ref{sec:killed}). Large sizes combine these ideas with an arithmetic analysis of the lattice overshoot (Section~\ref{sec:large}). In every region the analytic argument reduces the claim to finitely many inequalities on closed parameter boxes, which are verified by deterministic programs; we call the argument together with its verified inequalities a \emph{certificate}.

\paragraph{Status of the proof and of this paper.} The component arguments were developed over several stages and archived as separate manuscripts with their code and logs. This paper states the main theorem and proves the reductions of Section~\ref{sec:prelim} together with three general tools: the thinning transfer, the change-of-measure identity at the first passage, and the comparison principle (Sections~\ref{sec:finite} and~\ref{sec:tilt}). It states each component lemma with its exact scope as written in its own manuscript and explains how the components fit together. Lemmas used by only some components, such as the normalisation bound for $E_0$, the prefix-budget criterion and the estimates for harmonic modes, are stated with a reference to the manuscript that proves them. The component manuscripts are \ifwithsupplement reproduced unchanged in Appendix~C\else listed in Appendix~B and reproduced unchanged in the full version of this paper, which is kept in the folder \texttt{supplement} of the repository\fi, and the code, certificate tables and run logs are in the reproducibility archive described under \hyperref[sec:availability]{Data and code availability}. Section~\ref{sec:evidence} separates three kinds of evidence: checks recorded in the archive, including the replay of the certificates in an internal audit before assembly; checks re-executed during the preparation of this paper; and an independent numerical test written from scratch. The analytic derivations of most components have so far been checked only within the process that produced them. Theorem~\ref{thm:main} rests on these derivations until they are checked independently, and each component can be checked on its own, starting from its row in Table~\ref{tab:components} and its manuscript in \msloc.

\section{Reductions}\label{sec:prelim}

This section collects the facts about the two-sample statistic that every component uses: the representation of $D_{m,n}$ through a uniformly random word, the passage from real thresholds to integer lattice heights, the symmetry between the two one-sided events, a recursion for survival probabilities, and the treatment of trivial thresholds and of the three exceptional pairs. Throughout, $1\le m<n$, $N=m+n$, $p=m/N$, $q=n/N$, $\omega=mn/N=Npq$, $g=\gcd(m,n)$ and $B=\operatorname{lcm}(m,n)=mn/g$.

\subsection{The rank word}

Pool the two samples and sort them. Under the null hypothesis there are almost surely no ties, and the sequence of sample labels read in increasing order is a uniformly distributed word with $m$ letters of the first kind and $n$ of the second. For $0\le t\le N$ let $i_t$ and $j_t=t-i_t$ be the numbers of letters of the two kinds among the first $t$ letters.

\begin{lemma}\label{lem:word}
One has $D_{m,n}=\max_{0\le t\le N}|ni_t-mj_t|/(mn)$. Equivalently, if $X_1,\dots,X_N$ are independent Bernoulli$(p)$ variables, $X_t$ also denotes their partial sums, and $S_t=X_t-pt$, then $D_{m,n}$ has the law of $\max_t|S_t|/\omega$ under the conditional law given $X_N=m$.
\end{lemma}

\begin{proof}
The function $F_m-G_n$ is constant between consecutive pooled observations and equals $i_t/m-j_t/n=(ni_t-mj_t)/(mn)$ just after the $t$th one; it equals $0$ below the smallest observation. This gives the first formula. For the second, the conditional law of a Bernoulli$(p)$ word given $m$ successes is uniform on words with $m$ successes, whatever $p$ is, and $ni-mj=Ni-mt=N(i-pt)$ when $j=t-i$, so $(ni_t-mj_t)/(mn)=NS_t/(mn)=S_t/\omega$.
\end{proof}

\subsection{Real thresholds and lattice heights}

Since $ni-mj\in g\mathbb Z$, the statistic $D_{m,n}$ takes values in $B^{-1}\mathbb Z\cap[0,1]$.

\begin{lemma}\label{lem:lattice}
Let $0<d\le1$ and $H=\lceil Bd\rceil$. Then $\{D_{m,n}\ge d\}=\{D_{m,n}\ge H/B\}$, and its complement is the event that every prefix satisfies the strict inequality $|ni_t-mj_t|<gH$. Consequently $d\mapsto\PP(D_{m,n}\ge d)$ is constant on each interval $((H-1)/B,H/B]$. To verify \eqref{eq:dkwm} for all $d$ with $T_a\le T(d)\le T_b$ it suffices to verify it at $d=\min(H/B,d_b)$ for every integer $H$ with $(H-1)/B<d_b$ and $H/B\ge d_a$, where $T(d_a)=T_a$ and $T(d_b)=T_b$.
\end{lemma}

\begin{proof}
The first two statements follow from $D_{m,n}\in B^{-1}\mathbb Z$ and $|ni-mj|\ge gH\iff|ni-mj|/(mn)\ge H/B$. On each interval $((H-1)/B,H/B]$ the probability is constant while $2e^{-T(d)}$ decreases in $d$, so the binding point of the interval is its right end, or $d_b$ if the interval contains $d_b$.
\end{proof}

The last clause matters in practice. If a computation checks only the integer heights whose exponents $T(H/B)$ lie in $[T_a,T_b]$, it misses the real thresholds $d$ with $T(d)\le T_b<T(\lceil Bd\rceil/B)$. All finite certificates used below either check the guard heights $\lceil Bd_a\rceil$ and $\lceil Bd_b\rceil$ at the two ends of each threshold interval explicitly or certify closed real intervals of $d$ directly.

\subsection{Symmetry of the two one-sided events}

Let $D^+=\max_t(ni_t-mj_t)/(mn)$ and $D^-=\max_t(mj_t-ni_t)/(mn)$, so that $D_{m,n}=\max(D^+,D^-)$.

\begin{lemma}\label{lem:reversal}
$D^+$ and $D^-$ have the same distribution. Hence $\PP(D_{m,n}\ge d)=2\PP(D^+\ge d)-\PP(D^+\ge d,\,D^-\ge d)\le 2\PP(D^+\ge d)$, and the bound $\PP(D^+\ge d)\le e^{-T}$ implies \eqref{eq:dkwm} at $d$.
\end{lemma}

\begin{proof}
Reversing the word is a bijection of the set of words with $m$ letters of the first kind and therefore preserves the uniform law. If $(i'_t,j'_t)$ are the prefix counts of the reversed word, then $(i'_t,j'_t)=(m-i_{N-t},\,n-j_{N-t})$ and $ni'_t-mj'_t=-(ni_{N-t}-mj_{N-t})$. Hence reversal maps $D^+$ to $D^-$. The identity is inclusion--exclusion.
\end{proof}

Most components use the inequality of Lemma~\ref{lem:reversal} and bound the one-sided probability by $e^{-T}$. Components near the centre of the distribution use the identity itself: they bound the two-sided survival probability $\PP(D_{m,n}<d)$ from below directly, so that the overlap term $\PP(D^+\ge d,\,D^-\ge d)$ is not discarded. Such a bound does not imply the one-sided bound $e^{-T}$, and Table~\ref{tab:components} records which of the two kinds of statement each component proves.

\subsection{Survival probabilities and directed rounding}

\begin{lemma}\label{lem:recursion}
Let $A$ be a set of lattice points containing $(0,0)$, and let $\Phi(i,j)$ be the probability that a uniformly random word with $i$ letters of the first kind and $j$ of the second has all its prefix counts in $A$. Then $\Phi(0,0)=1$, $\Phi=0$ off $A$, and for $(i,j)\in A\setminus\{(0,0)\}$
\[
  \Phi(i,j)=\frac{i\,\Phi(i-1,j)+j\,\Phi(i,j-1)}{i+j},
\]
with $\Phi(-1,\cdot)=\Phi(\cdot,-1)=0$. If a function $\phi$ satisfies $\phi(0,0)\le1$, $\phi\le0$ off $A$, and $\phi(i,j)\le[i\phi(i-1,j)+j\phi(i,j-1)]/(i+j)$ on $A$, then $\phi\le\Phi$ everywhere, and $1-\phi(m,n)$ is an upper bound for the probability of leaving $A$.
\end{lemma}

\begin{proof}
Condition on the last letter. It is of the first kind with probability $i/(i+j)$, and given this the remaining prefix is uniform with counts $(i-1,j)$; the full word stays in $A$ if and only if $(i,j)\in A$ and the prefix stays in $A$. The comparison statement follows by induction on $i+j$, because the recursion has nonnegative coefficients.
\end{proof}

With $A$ the strict corridor of Lemma~\ref{lem:lattice}, $1-\Phi(m,n)=\PP(D_{m,n}\ge H/B)$. The finite certificates evaluate this recursion, or the equivalent recursion $c_{i,j}=p\,c_{i-1,j}+q\,c_{i,j-1}$ for the unnormalised Bernoulli masses divided by $\PP(X_N=m)$, in integer fixed-point arithmetic with every rounding directed so that the computed survival is a lower bound and the computed tail an upper bound. In the conditional form every division is rounded down. In the Bernoulli form the constrained numerator is rounded down and the unconstrained denominator up; the two directions are not interchangeable.

\subsection{Trivial thresholds and the exceptional pairs}

\begin{lemma}\label{lem:trivial}
For all $m<n$: \eqref{eq:dkwm} holds whenever $T(d)\le\log2$, and $\PP(D_{m,n}\ge d)=0$ for $d>1$. At $d=1$ the event $\{D_{m,n}\ge1\}$ consists of the two words in which the samples are completely separated, so $\PP(D_{m,n}\ge1)=2/\binom Nm$.
\end{lemma}

\begin{proof}
The first two statements are immediate since $2e^{-T}\ge1$ for $T\le\log 2$ and $D_{m,n}\le1$. The value $1$ requires $|ni-mj|=mn$ at some prefix, that is $(i,j)=(m,0)$ or $(0,n)$.
\end{proof}

\begin{proposition}\label{prop:exceptions}
For $(m,n)\in\{(1,2),(1,3),(2,3)\}$ inequality \eqref{eq:dkwm} fails at $d=1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:trivial} the failure at $d=1$ is equivalent to $e^{T(1)}>\binom Nm$. The values are listed below; in each case the Taylor polynomial of degree five of $e^{T(1)}$ already exceeds $\binom Nm$, and these comparisons are checked with exact fractions in the archive.
\begin{center}\small
\begin{tabular}{ccccc}\toprule
$(m,n)$&$T(1)=2\omega$&$\PP(D_{m,n}\ge1)$&$2e^{-T(1)}$&$e^{T(1)}$ vs.\ $\binom Nm$\\\midrule
$(1,2)$&$4/3$&$2/3$&$0.527$&$3.79>3$\\
$(1,3)$&$3/2$&$1/2$&$0.446$&$4.48>4$\\
$(2,3)$&$12/5$&$1/5$&$0.181$&$11.02>10$\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

By Lemma~\ref{lem:trivial}, Theorem~\ref{thm:main} needs to be proved only for $0<d\le1$ with $T(d)>\log 2$; the components below restate their scopes in these variables.

\section{Architecture of the proof}\label{sec:architecture}

The proof of Theorem~\ref{thm:main} assembles seventeen primary component lemmas. Their statements are given in Table~\ref{tab:components}, each with the archived manuscript or read-me file from which its scope is taken. A component lemma usually covers a larger closed domain than the part of the domain it is assigned to; the assignment below is chosen so that the assigned parts are disjoint and so that each real boundary value belongs to exactly one part.

\begin{table}[p]
\centering\small
\caption{Primary component lemmas. ``Two-sided'' means $\PP(D_{m,n}\ge d)\le2e^{-T}$; ``one-sided'' means $\PP(D^+\ge d)\le e^{-T}$, which implies the two-sided bound by Lemma~\ref{lem:reversal}. All statements are for samples from a common continuous distribution, $1\le m<n$, $n\ge4$, and real thresholds. Scopes are taken from the manuscript or read-me file of each component; for \lab{NEAR200}, \lab{NEAR245}, \lab{NEAR300}, \lab{FAR-B} and \lab{FAR-C} they are translated from Chinese read-me files and proof notes (Appendix~A). Manuscript numbers refer to Table~\ref{tab:supp}.}
\label{tab:components}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
Label & Statement (scope) & Source\\\midrule
\lab{R80} & Two-sided, $1\le m\le80$, every $n>m$, every $d>0$. Each row ends with an unbounded interval of $n$. & \supp{S01} (method, rows $\le50$); read-me and log for rows $\le80$\\
\lab{NEAR200} & Two-sided, $81\le m\le200$, $m<n\le4m$, $0.90\le T\le12$, both real guard heights included. & read-me and proof note in archive\\
\lab{FAR-A} & One-sided, $81\le m\le245$, $n\ge4m$, $T>0.90$, $0<d<1/2$. & \supp{S02}\\
\lab{FAR-B} & One-sided, $246\le m\le300$, $n\ge4m$, $0.90\le T\le10$. & \supp{S02}; read-me\\
\lab{FAR-C} & One-sided, $201\le m\le220$ with $2m\le n\le4m$ and $0.90\le T\le10$; $221\le m\le245$ with $2m\le n\le4m$ and $1\le T\le8$; $301\le m\le400$ with $n\ge4m$ and $1\le T\le8$. & \supp{S02}; read-me\\
\lab{NEAR245} & Two-sided, $201\le m\le245$, $m<n<2m$, $1\le T\le8$. & proof note in archive\\
\lab{NEAR300} & Two-sided, $246\le m\le300$, $m<n<4m$, $1\le T\le6$. & proof note in archive\\
\lab{NEAR350} & Two-sided, $301\le m\le350$, $m<n<4m$, $1\le T\le6$. & \supp{S03}\\
\lab{NEAR400} & Two-sided, $351\le m\le400$, $m<n<4m$, $1\le T\le6$. & \supp{S04}\\
\lab{LOW1} & Two-sided, all $m<n$, $n\ge4$, $T\le1$. & \supp{S17}, with \supp{S10}--\supp{S16}\\
\lab{HIGH36} & Two-sided, all $m<n$, $n\ge4$, $T\ge18/5$. & \supp{S26}, \supp{S27}, with \supp{S18}--\supp{S25}\\
\lab{BIG15} & Two-sided, all $n>m\ge15000$, every $d>0$. & \supp{S09}, with \supp{S05}--\supp{S08}\\
\lab{RATIO32} & Two-sided, $1<n/m\le3/2$ (equivalently $p\ge2/5$), every $d\ge0$. & \supp{S30}, with \supp{S28}, \supp{S29}\\
\lab{LOW729} & Two-sided, $m\ge729$, every ratio, $1\le T\le2$. & \supp{S32}, with \supp{S31}\\
\lab{MID-BASE} & Two-sided, $401\le m\le15000$, $p\le0.47$, $h=\omega d\ge25/(1+p)$, and $2.5\le T\le3.6$. & \supp{S34}, with \supp{S33}\\
\lab{MID-EXT} & With \lab{MID-BASE}: two-sided, $401\le m\le15000$, $p\le0.47$, $2\le T\le3.6$, no condition on $h$. & \supp{S35}\\
\lab{GAP} & Two-sided, $401\le m\le728$, $n>m$, $0<p\le2/5$, $1\le T\le2$. & \supp{S37}, \supp{S36}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering\small
\caption{The seven disjoint parts. $\mathcal R$ denotes $401\le m\le14999$ and $0<p<2/5$. Every row implicitly retains $1\le m<n$, $n\ge4$ and $0<d\le1$.}
\label{tab:partition}
\begin{tabularx}{\textwidth}{@{}c>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Part & Assigned region & Component lemmas\\\midrule
1 & $m\le400$, all ratios and thresholds & small-row assembly, Table~\ref{tab:small}\\
2 & $m\ge15000$, all ratios and thresholds & \lab{BIG15}\\
3 & $401\le m\le14999$, $2/5\le p<1/2$, all $T$ & \lab{RATIO32}\\
4 & $\mathcal R$, and $T\le1$ or $T\ge18/5$ & \lab{LOW1}; \lab{HIGH36}\\
5 & $\mathcal R$, $729\le m\le14999$, $1<T<2$ & \lab{LOW729} (proved for $1\le T\le2$)\\
6 & $\mathcal R$, $2\le T<18/5$ & \lab{MID-BASE} and \lab{MID-EXT}\\
7 & $\mathcal R$, $401\le m\le728$, $1<T<2$ & \lab{GAP} (proved for $1\le T\le 2$, $p\le2/5$)\\\bottomrule
\end{tabularx}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the component lemmas]
By Lemma~\ref{lem:trivial} we may assume $0<d\le1$. If $m\le400$, Part~1 applies; its assembly is given in Section~\ref{sec:small}. If $m\ge15000$, Part~2 applies. Otherwise $401\le m\le14999$. If $p\ge2/5$, Part~3 applies. In the remaining region $\mathcal R$, Part~4 covers $T\le1$ and $T\ge18/5$, so that $1<T<18/5$ remains. If $T\ge2$, Part~6 applies, because $p<2/5<0.47$ and $401\le m\le15000$. If $T<2$, Part~5 applies when $m\ge729$ and Part~7 when $m\le728$. The boundary values $p=2/5$, $T=1$, $T=2$ and $T=18/5$ are assigned to Parts~3, 4, 6 and 4 respectively; the integer cut points $400/401$, $728/729$ and $14999/15000$ leave no intermediate size. In every case the assigned component lemma contains the assigned region.
\end{proof}

The inclusion in the last sentence uses two short verifications. For Part~6, \lab{MID-EXT} requires no condition on $h=\omega d$; its internal case split uses the radius $r_*=25/[h(1+p)]$, and for $T\ge2$ and $m\ge401$ one has $r_*^2=1250/[mTq(1+p)^2]\le1250/802<25/16$ because $q(1+p)^2\ge1$ for $0\le p\le1/2$; thus $r_*\le5/4$, the largest radius treated in \supp{S35}. For Part~7, the region $T<2$, $p<2/5$, $401\le m\le728$ lies inside the domain of \lab{GAP}. The assembly script in the archive checks the partition exactly on all $6153$ cells induced by the rational cut points of Tables~\ref{tab:partition} and~\ref{tab:small}.

\subsection{The small-row assembly}\label{sec:small}

For $m\le80$, \lab{R80} treats every $n>m$ and every $d$. For $81\le m\le400$ apply \lab{LOW1} if $T\le1$ and \lab{HIGH36} if $T\ge18/5$. In the remaining range $1<T<18/5$ we have $d^2=T/(2\omega)<3.6/m\le3.6/81<1/4$, since $\omega=mq\ge m/2$; hence the hypothesis $d<1/2$ of \lab{FAR-A} holds automatically. The rows are then closed as in Table~\ref{tab:small}. The ratio boundaries are covered as follows: \lab{NEAR245} is strict at $n=2m$, which \lab{FAR-C} includes; \lab{NEAR300}, \lab{NEAR350} and \lab{NEAR400} are strict at $n=4m$, which \lab{FAR-B} and \lab{FAR-C} include; and \lab{NEAR200} includes $n=4m$.

\begin{table}[t]
\centering\small
\caption{Closing Part~1 for $81\le m\le400$ in the remaining threshold range $1<T<18/5$.}
\label{tab:small}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Rows $m$ & Bounded ratios & Unbounded ratios\\\midrule
81--200 & $m<n\le4m$: \lab{NEAR200} ($0.90\le T\le12$) & $n>4m$: \lab{FAR-A} ($T>0.90$, $d<1/2$)\\
201--220 & $m<n<2m$: \lab{NEAR245}; $2m\le n<4m$: \lab{FAR-C} ($0.90\le T\le10$) & $n\ge4m$: \lab{FAR-A}\\
221--245 & $m<n<2m$: \lab{NEAR245}; $2m\le n<4m$: \lab{FAR-C} ($1\le T\le8$) & $n\ge4m$: \lab{FAR-A}\\
246--300 & $m<n<4m$: \lab{NEAR300} ($1\le T\le6$) & $n\ge4m$: \lab{FAR-B} ($0.90\le T\le10$)\\
301--350 & $m<n<4m$: \lab{NEAR350} ($1\le T\le6$) & $n\ge4m$: \lab{FAR-C} ($1\le T\le8$)\\
351--400 & $m<n<4m$: \lab{NEAR400} ($1\le T\le6$) & $n\ge4m$: \lab{FAR-C} ($1\le T\le8$)\\\bottomrule
\end{tabularx}
\end{table}

\subsection{Dependencies among components}

Several primary components rest on earlier archived results, which are not primary components in Table~\ref{tab:components} because no part of the partition is assigned to them. They are the foundations manuscripts \supp{S05} and \supp{S06}; the integer-ratio theorem \lab{INT} (\supp{S07}); the theorem \lab{BIG500} for $m\ge5\times10^5$ (\supp{S08}); the $d\ge1/2$ theorem (\supp{S18}, \supp{S19}); the chain of theorems for $T\ge10$, $T\ge8$, $T\ge6$ and $T\ge4$ (\supp{S20}--\supp{S25}); and the near-equal theorem for $1<n/m\le53/47$ (\supp{S28}, \supp{S29}). Section~\ref{sec:large} describes the large-size results among them. Table~\ref{tab:deps} lists the logical antecedents named in each manuscript and read-me file. The archive also nests some antecedent packages inside later ones for convenience; nesting is not the same as logical use (for example, the package of \lab{MID-BASE} contains a copy of \lab{LOW729}, which \lab{MID-BASE} does not use). We extracted the nesting graph from the archive itself: it has $40$ distinct archive files and $29$ nesting edges and contains no cycle. The logical antecedents in Table~\ref{tab:deps} also form an acyclic graph. The two components used most widely are at its bottom. \lab{BIG15}, which \lab{HIGH36}, \lab{RATIO32} and every step of the threshold chain use directly, depends only on \lab{BIG500}, \lab{INT} and the foundations manuscripts, none of which uses a threshold or ratio component. \lab{R80}, whose rows are used by \lab{LOW1} (rows $m\le50$) and whose complete rows $m\le77$ are used by \lab{HIGH36}, \lab{RATIO32}, the near-equal theorem and the threshold chain, uses no other component.

\begin{table}[t]
\centering\small
\caption{Logical antecedents named in the component manuscripts and read-me files. In the chain of threshold theorems an arrow points from a result to the result it uses.}
\label{tab:deps}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Component & Uses\\\midrule
\lab{BIG15} & \lab{BIG500} (\supp{S08}) for $m\ge500000$; integer-ratio theorem \lab{INT} (\supp{S07}: $n=km$, $k\ge2$, $m\ge10000$); the $n\ge15m^2$ bound of \supp{S05}\\
\lab{BIG500} & \lab{INT}; first-crossing and saddle lemmas of \supp{S05}, \supp{S06}\\
\lab{HIGH36} & $T\ge4$ theorem (\supp{S24}, \supp{S25}) for $W=T/2\ge2$; \lab{BIG15} when $d$ is small enough to force $m>15000$; the $d\ge1/2$ theorem (\supp{S18}, \supp{S19}); complete rows $m\le77$ of \lab{R80}; its own finite kernel for $78\le m\le700$ (\supp{S27})\\
$T\ge4\to T\ge6\to T\ge8\to T\ge10$ & each uses the next (\supp{S24}, \supp{S23}, \supp{S22}, \supp{S21}), and each also uses the $d\ge1/2$ theorem and \lab{BIG15} directly; the $T\ge4$ step uses complete rows $m\le77$ of \lab{R80}; the $T\ge10$ theorem uses the $d\ge1/2$ theorem, \lab{BIG500}, \lab{BIG15}, \lab{R80} and the translated-endpoint comparison (\supp{S20})\\
\lab{RATIO32} & near-equal theorem $1<n/m\le53/47$ (\supp{S28}, \supp{S29}); for $2/5\le p\le0.47$ directly \lab{LOW1}, \lab{HIGH36}, \lab{LOW729}, \lab{BIG15} ($41$ transfer boxes), complete rows $m\le77$ of \lab{R80} and its own finite triangle $121\le n-m\le\lfloor m/2\rfloor$, $m\le728$. The near-equal theorem uses the same components and a finite rectangle $78\le m\le900$, $n-m\le120$\\
\lab{LOW1} & $T\le0.90$ theorem (\supp{S15}) $\to$ $T\le17/20$ theorem (\supp{S14}) $\to$ $T\le4/5$ notes (\supp{S10}--\supp{S13}) and the thinning rows $m\le50$ (\supp{S01}); five-mode certificate (\supp{S16}); the $n\ge15m^2$ bound of \supp{S05}\\
\lab{LOW729} & signed-residue kernel for $h\ge40$ (\supp{S31})\\
\lab{MID-EXT} & \lab{MID-BASE} (\supp{S34}), which uses the two-sided overlap note (\supp{S33})\\
\lab{GAP} & analytic lemmas from \supp{S18} (entropy dual), \supp{S20}, \supp{S21}, \supp{S22}, \supp{S24}; no tail bound for another sample size\\
\lab{FAR-A/B/C}, \lab{NEAR*} & no other component on the domains assigned to them here\\\bottomrule
\end{tabularx}
\end{table}

\section{Finite regions: exact counting and thinning}\label{sec:finite}

Part~1 contains infinitely many triples $(m,n,d)$ but only finitely many rows $m$. Within a row, bounded ratios $n\le4m$ give finitely many lattice problems, while unbounded ratios require an argument that transfers finitely many computations to all larger $n$. This section describes the exact computations and proves the transfer lemma used by \lab{R80}; the transfer for $n\ge4m$ in rows $81$--$400$ is the first-passage argument of Section~\ref{sec:tilt}.

\subsection{Directed integer arithmetic}

Most finite certificates evaluate the recursion of Lemma~\ref{lem:recursion} on the strict corridor. The exceptions are \lab{R80}, which counts paths with a determinant (Section~\ref{sec:thinning}), and the GMP engine of \lab{NEAR245} and the central counts of \lab{LOW1}, which use exact integer path counts. All of them accept a block of thresholds only through integer comparisons, and the recursion is evaluated in three arithmetic models.

In \lab{NEAR200} the conditional survival probability $\Phi$ is stored as an integer $f\le Q\Phi$ with $Q=2^{46}$. With $x=i+j\ge2$ and $z=i f(i-1,j)+j f(i,j-1)$, the update is $f=\lfloor z\lfloor 2^{64}/x\rfloor/2^{64}\rfloor$, which never exceeds $z/x$; by induction $0\le Q\Phi(i,j)-f(i,j)<2(i+j)$, so $(Q-f(m,n))/Q$ is an upper bound for the tail. Thresholds are processed in half-open blocks $(a,b]$ of $T$ of width at most $0.1$, and within a block each sample-size pair uses its smallest height, which gives the largest tail in the block. Several pairs are processed together on the intersection of their corridors; this intersection is contained in each individual corridor and therefore gives a valid lower bound for each survival probability. A tail bound is accepted only if $Q-f\le\lfloor 2QX/2^{192}\rfloor$, where $X/2^{192}$ is a rational lower bound for $e^{-t}$, $t=b$, obtained from $\lfloor2^{192}(1-t/2^{32})\rfloor$ by $32$ squarings rounded down; this is a lower bound because $(1-t/2^{32})^{2^{32}}\le e^{-t}$. The two real guard heights of Lemma~\ref{lem:lattice} are checked separately for every pair.

\lab{NEAR245} uses two complete and different engines on the same domain: a GMP integer computation with log-concavity in the corridor width and exact harmonic interpolation, and the conditional recursion on a $2^{-46}$ grid with an exponential lower bound from the alternating Taylor polynomial of degree nine for $e^{-T/16}$ followed by four squarings rounded down. \lab{NEAR300} uses the second engine. \lab{NEAR350} and \lab{NEAR400} use the Bernoulli-mass form with weights $\lfloor 2^{30}p\rfloor,\lfloor 2^{30}q\rfloor$, rounding the corridor numerator down and the unrestricted denominator up. The archived proof notes give the error bounds and the counts: for example \lab{NEAR200} checks $50580$ sample-size pairs, $493{,}417{,}358$ integer heights and $101{,}160$ real guards, and \lab{NEAR300} checks $44{,}990$ pairs and $618{,}264{,}617$ heights.

\subsection{The thinning transfer}\label{sec:thinning}

The following proposition, from \supp{S01}, transfers exact computations at a sample size $r$ to every $n$ in an interval $[r,s]$, including $s=\infty$.

\begin{proposition}[Thinning transfer]\label{prop:thinning}
Fix $m$ and $r\le n\le s\le\infty$, and let $q_r(t)=\PP(D_{m,r}\ge t)$. Put $b_*=\min(r,s-r)$ (and $b_*=r$ if $s=\infty$), take an integer $z\ge0$ with $20z^2\ge49b_*$, and let $\kappa=127/128$. Then for every $d>0$
\begin{align*}
  \PP(D_{m,n}\ge d)&\le q_r\bigl(u(d)\bigr), & u(d)&=\max\{0,\,1-s(1-d)/r\}\quad(s<\infty),\\
  \PP(D_{m,n}\ge d)&\le \min\{1,\,q_r(v(d))/\kappa\}, & v(d)&=\max\{u(d),\,d-z/r\},
\end{align*}
where $u\equiv0$ when $s=\infty$.
\end{proposition}

\begin{proof}
Keep a uniformly random subset of $r$ of the $n$ observations of the second sample, chosen independently of the data. The retained observations form a sample of size $r$ independent of the first sample, so their empirical distribution $G_r$ gives $D_{m,r}=\|F_m-G_r\|_\infty$ with the law of the two-sample statistic for sizes $(m,r)$. If $n>r$, let $G'$ be the empirical distribution of the omitted observations; then $G_n=(r/n)G_r+(1-r/n)G'$ and
\[
  D_{m,n}\le\tfrac rn D_{m,r}+\bigl(1-\tfrac rn\bigr)\|F_m-G'\|_\infty\le 1-\tfrac rn(1-D_{m,r}).
\]
Hence on $\{D_{m,n}\ge d\}$ we have $D_{m,r}\ge1-(n/r)(1-d)\ge u(d)$ for every choice of the subset, which gives the first inequality. For the second, fix on $\{D_{m,n}\ge d\}$ a point $x$ and a sign at which $\pm(F_m(x)-G_n(x))\ge d$, chosen as a function of the data only (for instance the first pooled rank where the threshold is reached). Let $k$ be the number of second-sample observations at or below $x$ and $Y$ the number of them retained, so that $Y$ is hypergeometric with mean $rk/n$ and $G_r(x)-G_n(x)=(Y-rk/n)/r$. For sampling without replacement of size $r$ from $n$, or equivalently of the $n-r$ omitted elements, the Hoeffding bound gives $\PP(\pm(Y-rk/n)>z\mid\text{data})\le e^{-2z^2/b}$ with $b=\min(r,n-r)\le b_*$. Since $2z^2/b_*\ge49/10>7\log2$, this probability is at most $2^{-7}$. On the complementary event the retained sample satisfies $D_{m,r}\ge d-z/r$, and it satisfies $D_{m,r}\ge u(d)$ in any case. Therefore $\PP(D_{m,r}\ge v(d))\ge\kappa\,\PP(D_{m,n}\ge d)$, which is the second inequality. If $n=r$ there is nothing to thin and both inequalities are trivial.
\end{proof}

The certificate of \lab{R80} covers each row by consecutive slabs $[r,s]$, the last of which is unbounded. On a slab it evaluates $q_r$ exactly by the Lindstr\"om--Gessel--Viennot determinant for non-intersecting paths described in \supp{S01}, and compares $q_r(v(d))/\kappa$ with $2e^{-2\omega_s d^2}$, where $\omega_s=ms/(m+s)$ (or $m$ when $s=\infty$). Because $2e^{-2\omega d^2}$ decreases in $\omega$ and $\omega_n\le\omega_s$ for $n\le s$, this comparison is sufficient for every $n$ in the slab. Thresholds are handled in blocks of consecutive anchor heights, comparing the tail at the left end of a block with the exponential target at the right end; all comparisons use integers and upward-rounded rational series for exponentials. The certificate for rows $1$--$80$ consists of $51{,}404$ accepted slabs and $14{,}292{,}007$ exact anchor counts.

\section{First passage under two Bernoulli tilts}\label{sec:tilt}

Away from the centre of the distribution, and for the unbounded ratios in rows $81$--$400$, the components bound the one-sided probability $\PP(D^+\ge d)$, which equals the probability that the walk $S_t$ of Lemma~\ref{lem:word} reaches $-h$, $h=\omega d$, before time $N$ under the bridge law (Lemma~\ref{lem:reversal}). The difficulty is that the walk is conditioned on its endpoint, so the classical exponential martingale of an unconditioned walk does not apply directly. The device shared by \lab{GAP}, \lab{HIGH36} and its antecedents, \lab{RATIO32}, and in modified forms \lab{BIG500} and \lab{BIG15}, is a change of measure that uses one Bernoulli law before the first passage and another after it. The prefix-budget method of \lab{FAR-A/B/C}, described at the end of this section, uses a different change of measure.

\subsection{Equal-entropy tilts}

For $0<p<1$, $q=1-p$ and $w>0$ put
\[
  b=\frac{e^{pw}-1}{e^w-1},\qquad a=e^{qw}b .
\]
A direct computation gives $1-b=e^{pw}(e^{qw}-1)/(e^w-1)$ and $1-a=(e^{qw}-1)/(e^w-1)$, hence
\begin{equation}\label{eq:tilt}
  \operatorname{logit}a-\operatorname{logit}b=w,\qquad \KL(p\,\|\,a)-\KL(p\,\|\,b)=p\log\frac ba+q\log\frac{1-b}{1-a}=-pqw+pqw=0,
\end{equation}
so $a$ and $b$ have the same relative entropy $K=\KL(p\|a)=\KL(p\|b)$ with respect to $p$. They lie on opposite sides of $p$: the function $\varphi(x)=(e^{xw}-1)/(e^w-1)$ is convex on $[0,1]$ with $\varphi(0)=0$ and $\varphi(1)=1$, so it lies below the diagonal, and therefore $b=\varphi(p)<p$ and $1-a=\varphi(q)<q$, that is, $b<p<a$. The components take $w=4\operatorname{atanh}d$.

\begin{lemma}[Change of measure at the first passage]\label{lem:com}
Let $\tau=\min\{t:S_t\le-h\}$, $O=-S_\tau-h\in[0,p)$, $r=N-\tau$ and $j=m-X_\tau$ on $\{\tau\le N\}$. For every nonnegative function $\psi$ of the stopped prefix,
\[
  \E_p\bigl[\mathbf 1_{\{\tau\le N,\ X_N=m\}}\psi\bigr]
  =e^{NK-wh}\,\E_b\bigl[\mathbf 1_{\{\tau\le N\}}\psi\,e^{-wO}\,\PP_a(\operatorname{Bin}(r,a)=j)\bigr],
\]
where $\E_c$ refers to independent Bernoulli$(c)$ letters. In particular the one-sided bridge probability $q_-=\PP(\tau\le N\mid X_N=m)$ satisfies
\[
  \sqrt{2\pi\omega}\,\PP_p(X_N=m)\,e^{wh-NK}\,q_-=\E_b\bigl[\mathbf 1_{\{\tau\le N\}}X_*\bigr],\qquad X_*=\sqrt{2\pi\omega}\,e^{-wO}\,\PP_a(\operatorname{Bin}(r,a)=j).
\]
\end{lemma}

\begin{proof}
By the strong Markov property at the stopping time $\tau$, the left side equals
\[
  \E_p\bigl[\mathbf 1_{\{\tau\le N\}}\psi\,\PP_p(\operatorname{Bin}(r,p)=j)\bigr].
\] Change the law of the prefix from Bernoulli$(p)$ to Bernoulli$(b)$; on the stopped prefix the likelihood ratio is $(p/b)^{X_\tau}(q/(1-b))^{\tau-X_\tau}$. Write the suffix probability as
\[
  \PP_p(\operatorname{Bin}(r,p)=j)=\PP_a(\operatorname{Bin}(r,a)=j)\,(p/a)^j\,(q/(1-a))^{r-j}.
\] Using $X_\tau=p\tau-h-O$, $\tau-X_\tau=q\tau+h+O$, $j=pr+h+O$ and $r-j=qr-h-O$, the logarithm of the product of the two factors is
\[
  \tau\KL(p\|b)+r\KL(p\|a)+(h+O)\bigl[(\operatorname{logit}b-\operatorname{logit}p)+(\operatorname{logit}p-\operatorname{logit}a)\bigr]=NK-w(h+O)
\]
by \eqref{eq:tilt}. The second statement is the case $\psi=1$ divided by $\PP_p(X_N=m)$, multiplied by $\sqrt{2\pi\omega}\,e^{wh-NK}$.
\end{proof}

The factor $\sqrt{2\pi\omega}\,\PP_p(X_N=m)\,e^{wh-NK}$ is close to $e^{2W}$, $W=T/2$. The components use the lower bound $\log[\sqrt{2\pi\omega}\,\PP_p(X_N=m)]+wh-NK\ge 2W+\log E_0$ with an explicit $E_0$ derived from an entropy-duality inequality (\supp{S18}) and Stirling's formula; in \lab{GAP} it reads $\log E_0=W(d^2/3+2d^4/15)-\min\{q/(6\omega),\,1/(12\omega)-pq/(12\omega+pq)\}$. Lemma~\ref{lem:com} reduces the problem to showing that $\E_b[\mathbf 1_{\{\tau\le N\}}X_*]\le E_0$, an expectation under an \emph{unconditioned} walk.

\subsection{Comparison with a fixed reference}

The quantity $X_*$ is large on some hits, and a pointwise bound on $X_*$ is too weak. The components compare $X_*$ with a reference variable $Y$ whose expectation is known.

\begin{lemma}[Comparison principle]\label{lem:compare}
Let $X_*,Y\ge0$ be functions of the stopped prefix with $\E_b[\mathbf 1_{\{\tau\le N\}}Y]\le U$. Suppose that for constants $L>0$ and $E_0$ with $E_0-LU\ge0$ the inequality $X_*-LY\le E_0-LU$ holds on every feasible first passage. Then $\E_b[\mathbf 1_{\{\tau\le N\}}X_*]\le E_0$; consequently $q_-\le e^{-T}$ under the hypothesis of the preceding paragraph.
\end{lemma}

\begin{proof}
Taking expectations, $\E_b[\mathbf 1_{\{\tau\le N\}}X_*]\le(E_0-LU)\PP_b(\tau\le N)+L\,\E_b[\mathbf 1_{\{\tau\le N\}}Y]\le E_0-LU+LU$, using $E_0-LU\ge0$ and $\PP_b(\tau\le N)\le1$.
\end{proof}

The essential restriction is that $L$, and every parameter that defines $Y$, must be fixed before the passage is observed. In \lab{HIGH36} and its antecedents, $Y$ is a two-point mixture of the probabilities that the all-$b$ walk ends at the two integers adjacent to a fixed real target $m-\beta h$, $\beta=1+(p-b)/(a-p)$, with fixed weights; its unconditional expectation is bounded by the largest value of a binomial two-point mixture, for which \supp{S26} proves a bound with a curvature gain proportional to $\theta(1-\theta)$, where $\theta$ is the weight of the upper point. In \lab{GAP}, $Y$ refers to the all-$b$ walk extended by a fixed number $\ell$ of auxiliary Bernoulli$(b)$ draws that are appended only to the reference, never to the true bridge; the comparison of the two conditional entropies is written as one signed integral of a Hessian and enclosed in interval arithmetic (\supp{S37}), and the closed parameter domain is covered by $1745$ boxes on which the pointwise inequality is verified in directed interval arithmetic, while $185$ further boxes are excluded because they contain no integer $401\le m\le728$. In \lab{RATIO32} and the near-equal theorem it extends, the same tilt is combined with a ballot lower bound and with an arithmetic analysis of the fractional parts of the overshoot along consecutive candidate hitting times (\supp{S28}, \supp{S30}).

The prefix-budget method of \lab{FAR-A/B/C} (\supp{S02}) works with the reversed word instead. A positive first passage read from the right occurs at a computable rank, and conditioning the null law on its first $j$ letters being of the first kind gives an explicit likelihood ratio $\Lambda_j(i,k)=\binom ij\binom Nj/[\binom kj\binom mj]$ at a first passage after $i$ letters of the first kind among $k$. A certificate supplies nonnegative weights $\mu_j$ with a total cost $\sum_j\mu_jC_j\le1$ and $\sum_j\mu_j\Lambda_j(i,k_i)\ge e^T$ at every admissible first passage; Section~1 of \supp{S02} shows that these two conditions imply $\PP(D^+\ge d)\le e^{-T}$. The parameter boxes are expressed in the compactified ratio $s=n/N\in[0,1]$, so that the endpoint $n=\infty$ is part of a closed box and the infinite range of ratios is covered by finitely many boxes.

\section{Killed walks near the centre}\label{sec:killed}

The components \lab{LOW1} (all sizes, $T\le1$), \lab{LOW729} ($m\ge729$, $1\le T\le2$) and \lab{MID-BASE}/\lab{MID-EXT} ($401\le m\le15000$, $2\le T\le3.6$) do not pass through the one-sided bound. They bound the two-sided survival probability $\PP(D_{m,n}<d)=\PP(|S_t|<h\ \text{for all }t\mid X_N=m)$ from below directly, so that the probability of crossing both walls, which by Lemma~\ref{lem:reversal} is the difference between twice the one-sided tail and the two-sided tail, is retained in the bound. In the Brownian limit this overlap is about $e^{-3T}$ relative to $2e^{-T}$, which is $5\%$ at $T=1$ and $0.25\%$ at $T=2$.

The basic estimate is the one-mode bound of \supp{S10}. With $h>1/2$, $\alpha=\pi/(2h)$ and
\[
  \rho=\frac{\operatorname{sinc}\alpha}{(\operatorname{sinc}p\alpha)^p(\operatorname{sinc}q\alpha)^q},\qquad\operatorname{sinc}u=\frac{\sin u}{u},
\]
it states that $\PP(D_{m,n}<d)\ge\rho^N/[(2\lceil h\rceil-1)\PP_p(X_N=m)]$. The proof uses the function $f(x)=e^{zx}\cos(\alpha x)$ with $z=\log[q\sin(p\alpha)/(p\sin(q\alpha))]$. For the unkilled walk one step multiplies $f$ by exactly $\rho$, and $f\le0$ at every point that a step from inside the corridor can reach outside it, so the $N$-step transition matrix $K$ of the walk killed on leaving $(-h,h)$, restricted to the integer levels of the corridor, satisfies $Kf\ge\rho^Nf$. The matrix $K$ is totally nonnegative, so its eigenvalues are real and nonnegative and its trace is at least $\rho^N$. The survival probability equals the central entry $K(0,0)$ divided by $\PP_p(X_N=m)$, and \supp{S10} shows with a discrete four-functions inequality that the central entry dominates every diagonal entry, so that $(2\lceil h\rceil-1)K(0,0)\ge\operatorname{tr}K$. The stated bound follows. The later components replace it by packets of finitely many modes, $G(y,\theta)=\sum_{j\ \mathrm{odd}}e^{B_jy-\theta\gamma_j}\cos(\nu_jy)+\sum_{j\ \mathrm{even}}D_je^{B_jy-\theta\gamma_j}\sin(\nu_jy)$ with $y=x/h$, $\theta=tpq/h^2$ and $\nu_j=\pi j/2$, which are exact space-time harmonic functions of the unkilled walk (\supp{S31}, \supp{S32}). Stopping the resulting martingale at the first exit or at a fixed remaining time and comparing it at the terminal time with Stirling bounds for the binomial endpoint gives a lower bound for the survival probability. The remaining errors are the sign of $G$ on the two walls after a one-step overshoot and the terminal comparison; both are bounded on closed parameter boxes. \lab{LOW1} uses five modes together with exact central counts for the finitely many rows where the analytic bound is insufficient; \lab{LOW729} uses $17$ modes with a stopping time adapted to the radius $h$ and a certified uniform error $\epsilon=7/250000$; \lab{MID-BASE} uses $21$ modes with endpoint and collar error $2.4\cdot10^{-6}$, and \lab{MID-EXT} adapts the terminal time to the radius for $1\le r_*\le5/4$.

The mode computations in \lab{LOW729}, \lab{MID-BASE} and \lab{MID-EXT} are outward-rounded interval evaluations supported by MPFR rather than exact rational computations; intermediate arrays are stored in IEEE binary64, and the archived instructions require fast-math optimisation and fused multiply--add contraction to be disabled. The margins are small: \supp{S32} records that the smallest accepted lower bound in its scalar certificate exceeds $10^{-6}$, and that its sufficient criterion is negative at $(m,n,T)=(676,677,2)$, a point outside its domain at which the true margin, computed by exact counting, exceeds $0.018$. These pieces are therefore the ones whose error analysis most needs independent checking (Section~\ref{sec:limits}).

\section{Large sample sizes}\label{sec:large}

Part~2 rests on a sequence of results with decreasing size thresholds. The foundations manuscript \supp{S05} proves \eqref{eq:dkwm} for all thresholds when $m\ge10^{11}$ or $n\ge15m^2$; for the latter it uses a scalar rank supermartingale, Ville's inequality and reversal to obtain $\PP(D_{m,n}\ge d)\le2\exp[-sT-s^2T^2/(9m)]$ with $s=n/N$, which suffices when $n\ge15m^2$. The localized first-crossing manuscript \supp{S06} bounds the likelihood correction in expectation at the first crossing rather than uniformly over crossing times, and pays it with an arithmetic estimate on the weighted lattice overshoot; it proves the one-sided bound for non-integer ratios with $m\ge10^7$. Integer ratios $n=km$ are treated separately in \supp{S07} through the first-passage generating function $F=1+xF^{k+1}$ of the bridge with steps $+k$ and $-1$ and a renewal representation of the crossing probability; it proves \eqref{eq:dkwm} for $k\ge2$ and $m\ge10^4$, uniformly in $k$. \lab{BIG500} (\supp{S08}) lowers the size threshold for non-integer ratios to $5\times10^5$, and \lab{BIG15} (\supp{S09}) to $15000$, by combining a quantitative profile of the rank tilt, a lower bound for the probability of crossing both signs, which is subtracted using the identity of Lemma~\ref{lem:reversal}, and a sum over nested time windows of the discrete overshoot. The certificates of \lab{BIG500} and \lab{BIG15} use only exact rational arithmetic in Python; \lab{BIG15} covers its domain with $881$ closed boxes in $(m,\lambda,T)$, $\lambda=m/N$.

\section{Verification and evidence}\label{sec:evidence}

This section reports the evidence for the component lemmas and for Theorem~\ref{thm:main} in three groups. The groups differ in who carried out the check and in whether it can be repeated from the archive alone.

\subsection{Checks recorded in the archive}

Every component package contains its source code, its certificate tables and the logs of the runs that produced them, together with SHA-256 digests. The master manuscript of the archive records that the inputs on the main chain were read and their certificates computationally replayed in an internal audit before assembly; it also states that the assembly step itself did not rerun every historical submodule. The assembly package supplies a script that checks the archive identities and the partition of Table~\ref{tab:partition}. These checks were carried out by the same process that produced the components.

\subsection{Checks re-executed for this paper}

During the preparation of this paper the following were re-executed on a separate machine (Windows, Python~3.14, standard library); their outputs are in the folder \texttt{independent\_checks} of the repository (see \hyperref[sec:availability]{Data and code availability}). The assembly script \texttt{verify\_bundle.py} passed all three of its checks: identities of the $23$ top-level packages and their nested archives, the exact assignment of all $6153$ cut-point cells to the seven parts, and the strict inequalities of Proposition~\ref{prop:exceptions} in exact fractions. The rational certificate of \lab{BIG15} (\texttt{replay.py}, all four phases) passed; it recomputes the new tables for non-integer ratios with $15000\le m<500000$. The rational certificate of \lab{BIG500} (\texttt{certificate.py}) and the exact cross-check of the integer-ratio recursion reproduced their archived logs line for line. To test whether the \lab{BIG15} checker is sensitive to its inputs, we modified it in two ways: removing the window overshoot gain from the accepted quantity made $108$ of its $161$ middle-threshold bands fail, and lowering the size threshold from $15000$ to $12000$ made $11$ bands fail, whereas the unmodified checker accepts all bands with a smallest gain-to-cost ratio of $1.049$. The other certificates were not re-run for this paper; their replay in the internal audit is recorded in the archive, which gives the commands. Apart from \lab{R80}, which uses only the Python standard library, they need a C++17 compiler: \lab{NEAR350}, \lab{NEAR400}, \lab{HIGH36}, \lab{RATIO32} and \lab{GAP} use $128$-bit integers and no external library, the engines of \lab{NEAR200}, \lab{NEAR245}, \lab{NEAR300} and \lab{FAR-A/B/C} and the central counts of \lab{LOW1} use GMP, and the mode computations of \lab{LOW729}, \lab{MID-BASE} and \lab{MID-EXT} use MPFR.

\subsection{Independent numerical test}\label{sec:numerics}

To test the statement of Theorem~\ref{thm:main} independently of the component programs, we wrote a separate program, kept in the folder \texttt{independent\_checks} of the repository, that evaluates the recursion of Lemma~\ref{lem:recursion} in the form $\Psi(i,j)=[i\Psi(i-1,j)+j\Psi(i,j-1)]/(i+j)$ for the exit probability $\Psi=1-\Phi$, which avoids cancellation, and computes the two-sided and both one-sided tails at every lattice height. It scans real thresholds adaptively: between two evaluated heights the tail is bounded by its value at the left height and the target by its value at the right height, so the two-sided scans cover every real threshold in the scanned interval; the one-sided maxima over $T\in[0.05,8]$ in Table~\ref{tab:numerics} are maxima over lattice heights. The program uses binary64 arithmetic. On all pairs with $m<n\le16$ it was compared with the same recursion in exact fractions at every lattice height, and the largest relative difference was $7.6\times10^{-16}$. It is a test, not a certificate.

\begin{table}[t]
\centering\small
\caption{Independent numerical test. Ratios are $\PP(D_{m,n}\ge d)/(2e^{-T})$ (two-sided) and $\max\{\PP(D^+\ge d),\PP(D^-\ge d)\}/e^{-T}$ (one-sided); values below one mean the inequality holds. The one-sided ratio refers to a stronger inequality, which Theorem~\ref{thm:main} does not assert. In the rows for $n=2m$ and for $15$ values of $m$ the one-sided ratio is scanned over all $T\in[0.05,8]$.}
\label{tab:numerics}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X r r r@{}}
\toprule
Check & Pairs & Max.\ two-sided & Max.\ one-sided\\\midrule
Calibration: $(1,2)$, $(1,3)$, $(2,3)$ & 3 & $1.264556$, $1.120422$, $1.102318$ & --\\
Calibration: $(1,4)$, $(2,4)$ & 2 & $0.990606$, $0.959461$ & --\\
Calibration: $m=n=457$, $458$ & 2 & $1.00000053$, $0.99999927$ & --\\
All pairs with $4\le n\le100$, every lattice height & 4947 & $0.9906$ at $(1,4)$ & $1.0388$ at $(2,4)$\\
$n=2m$, $m\in\{50,100,150,200\}$, all $T\in[\log2,8]$ & 4 & $0.9798$ at $(200,400)$ & $0.9968$\\
$15$ values of $m$ in $[201,1000]$ near the cut points, 15--17 ratios each, all $T\in[\log2,8]$ & 241 & $0.9900$ at $(1000,2000)$ & $0.9986$\\
$10$ values of $m$ in $[401,15000]$, $n$ up to $25m+1$, $11$ sampled $T\in[0.75,4.5]$ & 63 & $0.9966$ at $(15000,30000)$ & $0.9978$\\\bottomrule
\end{tabularx}
\end{table}

The calibration rows reproduce the values of Wei and Dudley, including the threshold $458$ for equal sizes. In all other rows the two-sided inequality holds. In the scans with $m\ge50$ the two one-sided tails agree to within $1.6\times10^{-15}$ at every tested point, as Lemma~\ref{lem:reversal} requires. For each of the $15$ values of $m$ between $201$ and $1000$, the largest two-sided ratio over all ratios $n/m$ occurs at $n=2m$ and at $T$ between $2.03$ and $2.41$, which belongs to Part~6 when $m\ge401$. Across rows, however, the largest ratio grows with $m$: along $n=2m$ it rises from $0.965$ at $m=50$ and $0.973$ at $m=100$ through $0.985$ at $m=400$ to $0.990$ at $m=1000$, and the sampled thresholds at $m=15000$ already give $0.9966$. That value occurs at $T=4.5$, the largest sampled threshold, so it is only a lower bound for the maximum over its row. In the tested pairs the smallest margins are therefore at the largest sizes, in Part~2, where the proof uses the analytic argument of \lab{BIG15}; within the fully scanned rows $m\le1000$ they lie in Part~6.

The one-sided inequality $\PP(D^\pm\ge d)\le e^{-T}$ held at every tested threshold in the scans with $m\ge50$. Among all pairs with $n\le100$ it fails at exactly two, $(2,4)$ at $d=1/2$ and $(3,6)$ at $d=1/3$, where exact counting gives $\PP(D^+\ge d)=8/15>e^{-2/3}$ and $9/14>e^{-4/9}$ respectively. Both failures lie below $T=\log2$, where Theorem~\ref{thm:main} holds trivially, and outside the scope of every one-sided component in Table~\ref{tab:components}.

Two general lemmas were also tested on random instances, with the results in Table~\ref{tab:lemmatests}. Neither test found a violation: in every nontrivial instance the left side of Proposition~\ref{prop:thinning} stayed below the right side, and the lower bound for $E_0$ quoted after Lemma~\ref{lem:com} held with positive slack in both domains.

\begin{table}[t]
\centering\small
\caption{Random tests of two general lemmas. For Proposition~\ref{prop:thinning} the ratio is the left side divided by the right side, over the instances with $n>r$ in which the right side is below one. For the bound on $E_0$ the slack is the left side minus the right side, evaluated with $50$ significant digits.}
\label{tab:lemmatests}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}X r >{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Statement & Domain & Instances & Result\\\midrule
Proposition~\ref{prop:thinning}: first and second inequality; case $s=\infty$ & $m\le80$, $m<r\le400$; $r\le n\le s\le3r$, or $s=\infty$ and $r\le n\le30r$ & $12000$ ($8376$ nontrivial) & largest ratios $0.99992$, $0.983$; $0.870$\\
Bound on $E_0$, domain of \lab{GAP} & $401\le m\le728$, $p\le2/5$, $1\le T\le2$ & $5000$ & smallest slack $3.8\times10^{-6}$\\
Bound on $E_0$, wider domain & $m\le20000$, $m<n\le60m+1$, $0.7\le T\le12$, $d<1/2$ & $5000$ & smallest slack $9.6\times10^{-8}$\\\bottomrule
\end{tabularx}
\end{table}

\subsection{Scope and limitations}\label{sec:limits}

Three limitations affect how Theorem~\ref{thm:main} should currently be read. First, the analytic derivations of the components, in particular the killed-walk estimates of \lab{LOW1}, \lab{LOW729} and \lab{MID-BASE}/\lab{MID-EXT}, the auxiliary-reference argument of \lab{GAP}, the threshold chain behind \lab{HIGH36}, the overshoot analysis of \lab{RATIO32}, and the large-size arguments of \lab{BIG15}, \lab{BIG500} and the integer-ratio theorem, have been checked only within the process that produced them. Second, the certificates of all components except \lab{BIG15} and \lab{BIG500} were replayed only in the internal audit recorded in the archive and were not re-run for this paper. Several of them rely on MPFR-supported floating-point enclosures with explicit error inflation, so the compiler settings recorded in the archive (no fast-math, no fused multiply--add contraction) are part of their assumptions. Third, the proof has not been formalised in a proof assistant. The numerical test of Section~\ref{sec:numerics} cannot replace any of these checks, because it covers finitely many pairs and is not rigorous; it does show that the theorem is consistent with exact computation wherever we tested it, and it shows where the margins are smallest.

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} and the equal-size theorem of Wei and Dudley together give the classification that Wei and Dudley conjectured: the two-sample analogue of Massart's inequality holds for all pairs of sample sizes except $457$ equal-size pairs and the three unequal pairs $(1,2)$, $(1,3)$, $(2,3)$. Two features of the proof reflect the structure of the problem. The first concerns unbounded ratios. As $n\to\infty$ with $m$ fixed, $G_n$ converges uniformly to the common distribution function, so the two-sample statistic converges in law to the one-sample statistic of size $m$ and $T$ converges to $2md^2$; the one-sided form of \eqref{eq:dkwm} then becomes the one-sample one-sided inequality, proved by Massart for $T\ge\log2$ and by Reeve for all thresholds \cite{Massart,Reeve}. The certificates of \lab{FAR-A/B/C} use the compactified ratio $s=n/N$, in which this limit is the boundary value $s=1$ of a closed box rather than a separate case. The second feature concerns where the margin is smallest. Within each fully scanned row $m\le1000$ the largest ratio occurs on the coarse lattice $n=2m$ at thresholds $T$ between $2.03$ and $2.41$, where the Brownian-bridge limit $1-e^{-3T}$ of the ratio already exceeds $0.997$, so that the finite-size corrections decide the sign. Across rows the margin shrinks roughly like $m^{-1/2}$. The finite certificates therefore meet their smallest margins in the largest rows they cover, and from $m=15000$ on the proof uses the analytic argument of \lab{BIG15} instead of computations over a growing range of sizes.

The numerical test also bears on a sharper one-sided statement. In the full scans of Table~\ref{tab:numerics}, which cover unequal pairs with $50\le m\le1000$, the one-sided bound $\PP(D^+\ge d)\le e^{-T}$ held at every lattice height with $0.05\le T\le8$, including thresholds well below $\log 2$, and among all pairs with $n\le100$ it fails only at $(2,4)$ and $(3,6)$. For equal sizes it fails for every $n$: at the smallest lattice height $d=1/n$ one has $T=1/n$ and $\PP(D^+\ge1/n)=\binom{2n}{n-1}/\binom{2n}{n}=n/(n+1)$, which exceeds $e^{-1/n}$ because $\log(1+1/n)<1/n$. Whether the one-sided inequality with constant one holds for all unequal pairs with $n\ge4$ other than $(2,4)$ and $(3,6)$ is left open.

\section*{Use of AI systems}
\addcontentsline{toc}{section}{Use of AI systems}

Most of the component proofs, together with their certificates and code, were generated by the author in collaboration with GPT-6.2 Astra (OpenAI). Parts of the argument were understood and checked by the author and by Claude Opus 5.5 (Anthropic). Claude Opus 5.5 also wrote and ran the independent numerical test of Section~\ref{sec:numerics}, re-executed the certificates listed in Section~\ref{sec:evidence}, and drafted this manuscript from the component manuscripts. Not every component proof has been read and understood by a human, and the author takes responsibility for the content of this paper.

\section*{Data and code availability}
\phantomsection\label{sec:availability}
\addcontentsline{toc}{section}{Data and code availability}

The reproducibility archive \texttt{Wei\_Dudley\_unequal\_DKWM\_master\_review\_20261209.zip} (SHA-256 \archivesha) contains all component packages with their code, certificate tables, logs and replay instructions, together with a table that maps each label of this paper to its archive file and digest. It is available at \archiveurl, together with the independent test programs and their output. \ifwithsupplement The component manuscripts are reproduced in Appendix~C.\else The full version of this paper, which reproduces the component manuscripts in its Appendix~C, is in the folder \texttt{supplement} of the repository.\fi


\appendix

\section{Component labels and archive files}\label{app:labels}

The reproducibility archive identifies each component by the label used in this paper. Its file \texttt{ARTIFACTS.tsv} records, for each label, the archive file, its SHA-256 digest, its primary document, its replay command and its scope. The packages of the labels \lab{NEAR200}, \lab{NEAR245} and \lab{NEAR300} contain proof notes in Chinese rather than typeset manuscripts; their methods are described in Section~\ref{sec:finite}, and their notes, code and logs are in the archive. The manuscript \supp{S01} in the package of \lab{R80} was written when the certificate covered the rows $m\le50$; the same programs were then run for the rows $51\le m\le80$, and the package's read-me file and the log \texttt{certified\_rows\_1\_80.log} state and record the extended result. The packages of \lab{FAR-A}, \lab{FAR-B} and \lab{FAR-C} share one method manuscript (\supp{S02}) and differ in their certificate tables; \supp{S02} states the ranges of \lab{FAR-A}, and the ranges of \lab{FAR-B} and \lab{FAR-C} are stated in the Chinese read-me files of their packages. The directory \texttt{lemmas/} in the package of \lab{GAP} contains renamed copies of five earlier manuscripts that contain the lemmas it cites: \texttt{centered\_dual.pdf} is \supp{S18}, \texttt{tilt\_quantities.pdf} is \supp{S20}, \texttt{hermite\_tilt.pdf} is \supp{S21}, \texttt{modal\_stirling.pdf} is \supp{S22}, and \texttt{normalization\_overshoot.pdf} is \supp{S24}; they are reproduced once in \msloc.

\section{Notes on the archived manuscripts}\label{app:notes}

The manuscripts listed in Table~\ref{tab:supp} are reproduced in \msloc{} exactly as archived, without editing. They were written as dated working notes between stages of the project, on 9 December 2026 or earlier, and each was prepared to be checked on its own. This explains several features of their wording. Their author lines describe them as private or internal notes, because they were not intended for publication when written. Statements such as ``this does not settle the general conjecture'' refer to the region covered by that note at the time it was written; Theorem~\ref{thm:main} is the assembly of these regions described in Section~\ref{sec:architecture}. One manuscript (\supp{S02}) refers to two baseline results by internal file identifiers; those results are the $T\le0.90$ theorem (\supp{S15}) and the $d\ge1/2$ theorem (\supp{S18}). Notation is defined separately in each manuscript and differs in places from this paper; for example several manuscripts write $\lambda=m/N$ and $s=n/N$ where this paper writes $p$ and $q$.

\newpage
\begin{center}\small
\begin{longtable}{@{}l l l r l@{}}
\caption{Archived manuscripts reproduced in \msloc, in dependency order. The digest is the first 16 hexadecimal digits of the SHA-256 of the PDF file.}\label{tab:supp}\\
\toprule
No. & Component & Title (abbreviated) & Pages & SHA-256 prefix\\\midrule\endfirsthead
\toprule No. & Component & Title (abbreviated) & Pages & SHA-256 prefix\\\midrule\endhead
S01 & \lab{R80} & Conditional thinning certificate & 3 & \texttt{8aad6ab66010a5f7}\\
S02 & \lab{FAR-A/B/C} & First-hit budgets, infinite ratio & 5 & \texttt{321c3a9bb8290817}\\
S03 & \lab{NEAR350} & Complete block, sizes 301--350 & 3 & \texttt{602a25c9808e33be}\\
S04 & \lab{NEAR400} & Complete block, sizes 351--400 & 3 & \texttt{f31e95ff8df640e6}\\
S05 & foundations & Quantitative reduction & 8 & \texttt{fe234210396f7ffb}\\
S06 & foundations & Localizing the first crossing & 6 & \texttt{e37458cc8ebd2b1b}\\
S07 & \lab{INT} & Integer sample ratios & 3 & \texttt{4ef12c4e07dad597}\\
S08 & \lab{BIG500} & All-threshold cutoff $5\times10^5$ & 9 & \texttt{2d587353597651a7}\\
S09 & \lab{BIG15} & Localized first-hit proof & 10 & \texttt{bf760bb8d1ec735c}\\
S10 & \lab{LOW1} & Two complementary regions & 3 & \texttt{eb50fdd672bcf335}\\
S11 & \lab{LOW1} & Central region $T\le4/5$ & 2 & \texttt{8ce3bcb75a45e48b}\\
S12 & \lab{LOW1} & Quadrature for central returns & 2 & \texttt{f8aef9db385c043b}\\
S13 & \lab{LOW1} & Center-weighted trace estimates & 2 & \texttt{810783859113010a}\\
S14 & \lab{LOW1} & Central region to $17/20$ & 2 & \texttt{9d3b521a30bcf9ee}\\
S15 & \lab{LOW1} & All sizes through $T=9/10$ & 2 & \texttt{360325f7b1955e5a}\\
S16 & \lab{LOW1} & Five-mode certificate & 3 & \texttt{ec6fcd2cdb94ebfc}\\
S17 & \lab{LOW1} & All sizes through $T=1$ & 2 & \texttt{ce094f3eb5ab781a}\\
S18 & $d\ge1/2$ & Above half the raw scale & 3 & \texttt{db6f141b30f565ca}\\
S19 & $d\ge1/2$ & Two-dimensional certificates & 3 & \texttt{fd313f25753bb654}\\
S20 & $T\ge10$ input & Translated-endpoint comparison & 5 & \texttt{c31f3761432c7c9f}\\
S21 & $T\ge10$ & Above normalized exponent ten & 5 & \texttt{a557985fb210c10d}\\
S22 & $T\ge8$ & Exponent at least eight & 3 & \texttt{af39fa7d4d1c88ee}\\
S23 & $T\ge6$ & Exponent at least six & 3 & \texttt{d50e2802c7f7e08e}\\
S24 & $T\ge4$ & Exponent four & 4 & \texttt{3335d15753c958f2}\\
S25 & $T\ge4$ & Finite corridor certificate & 2 & \texttt{8bcb1444fb9eb1da}\\
S26 & \lab{HIGH36} & Interpolation loss and mixture gain & 3 & \texttt{b0a09036548e92b8}\\
S27 & \lab{HIGH36} & Finite corridor certificate & 2 & \texttt{b8efac7a1a8b2286}\\
S28 & near-equal & Ratio $1<n/m\le53/47$ & 4 & \texttt{b2399f127ac6dcd6}\\
S29 & near-equal & Finite corridor certificate & 2 & \texttt{80d1314f9ef64592}\\
S30 & \lab{RATIO32} & Ratio $1<n/m\le3/2$ & 2 & \texttt{47ef09b83be8c002}\\
S31 & \lab{LOW729} & Signed-residue bridge kernel & 3 & \texttt{682f51faab910878}\\
S32 & \lab{LOW729} & Radius-adaptive endpoint kernel & 3 & \texttt{4e823f917f140765}\\
S33 & \lab{MID-BASE} & Two-sided overlap & 4 & \texttt{a49dbc62fe25ce12}\\
S34 & \lab{MID-BASE} & First-entrance overshoot gain & 2 & \texttt{d911ba4747f1d9a1}\\
S35 & \lab{MID-EXT} & Adaptive terminal duration & 2 & \texttt{f657e61d81328b94}\\
S36 & \lab{GAP} & Auxiliary Bernoulli draws & 4 & \texttt{d90eb78a69080d11}\\
S37 & \lab{GAP} & Closing the residual strip & 3 & \texttt{047c8d903a0b579e}\\\bottomrule
\end{longtable}
\end{center}

\ifwithsupplement
\clearpage
\section{Archived component manuscripts}\label{app:supp}
\phantomsection\label{supp:S01}\suppdoc{S01}{S01-R80-thinning}{R80}{Conditional thinning certificate}
\phantomsection\label{supp:S02}\suppdoc{S02}{S02-FAR-prefix-budget}{FAR-A/B/C}{First-hit budgets and infinite ratio}
\phantomsection\label{supp:S03}\suppdoc{S03}{S03-NEAR350-finite-block}{NEAR350}{Complete block 301-350}
\phantomsection\label{supp:S04}\suppdoc{S04}{S04-NEAR400-finite-block}{NEAR400}{Complete block 351-400}
\phantomsection\label{supp:S05}\suppdoc{S05}{S05-FOUND-foundations}{foundations}{Quantitative reduction}
\phantomsection\label{supp:S06}\suppdoc{S06}{S06-FOUND-localized-first-crossing}{foundations}{Localizing the first crossing}
\phantomsection\label{supp:S07}\suppdoc{S07}{S07-INT-integer-ratio}{INT}{Integer sample ratios}
\phantomsection\label{supp:S08}\suppdoc{S08}{S08-BIG500-first-hits}{BIG500}{All-threshold cutoff 500000}
\phantomsection\label{supp:S09}\suppdoc{S09}{S09-BIG15-localized}{BIG15}{Localized first-hit proof}
\phantomsection\label{supp:S10}\suppdoc{S10}{S10-LOW1a-adaptive-bridge}{LOW1}{Two complementary regions}
\phantomsection\label{supp:S11}\suppdoc{S11}{S11-LOW1b-degree-three}{LOW1}{Central region to 4/5}
\phantomsection\label{supp:S12}\suppdoc{S12}{S12-LOW1c-midpoint-trace}{LOW1}{Quadrature for central returns}
\phantomsection\label{supp:S13}\suppdoc{S13}{S13-LOW1d-weighted-trace}{LOW1}{Center-weighted trace estimates}
\phantomsection\label{supp:S14}\suppdoc{S14}{S14-LOW1e-central-strips}{LOW1}{Central region to 17/20}
\phantomsection\label{supp:S15}\suppdoc{S15}{S15-LOW1f-quintic-central}{LOW1}{All sizes through T=9/10}
\phantomsection\label{supp:S16}\suppdoc{S16}{S16-LOW1g-nona-central}{LOW1}{Five-mode certificate}
\phantomsection\label{supp:S17}\suppdoc{S17}{S17-LOW1-all-sizes-T1}{LOW1}{All sizes through T=1}
\phantomsection\label{supp:S18}\suppdoc{S18}{S18-HALF-half-threshold}{d>=1/2}{Above half the raw scale}
\phantomsection\label{supp:S19}\suppdoc{S19}{S19-HALF-rectangle}{d>=1/2}{Two-dimensional certificates}
\phantomsection\label{supp:S20}\suppdoc{S20}{S20-TEC-moderate}{T>=10 input}{Translated-endpoint comparison}
\phantomsection\label{supp:S21}\suppdoc{S21}{S21-T10-reverse}{T>=10}{Above normalized exponent ten}
\phantomsection\label{supp:S22}\suppdoc{S22}{S22-T8-addendum}{T>=8}{Exponent at least eight}
\phantomsection\label{supp:S23}\suppdoc{S23}{S23-T6-addendum}{T>=6}{Exponent at least six}
\phantomsection\label{supp:S24}\suppdoc{S24}{S24-T4-addendum}{T>=4}{Exponent four}
\phantomsection\label{supp:S25}\suppdoc{S25}{S25-T4-finite-kernel}{T>=4}{Finite corridor certificate}
\phantomsection\label{supp:S26}\suppdoc{S26}{S26-HIGH36-phase}{HIGH36}{Interpolation loss and mixture gain}
\phantomsection\label{supp:S27}\suppdoc{S27}{S27-HIGH36-finite-kernel}{HIGH36}{Finite corridor certificate}
\phantomsection\label{supp:S28}\suppdoc{S28}{S28-NEAR47-near47}{near-equal}{Ratio up to 53/47}
\phantomsection\label{supp:S29}\suppdoc{S29}{S29-NEAR47-finite-kernel}{near-equal}{Finite corridor certificate}
\phantomsection\label{supp:S30}\suppdoc{S30}{S30-RATIO32-extension}{RATIO32}{Ratio up to 3/2}
\phantomsection\label{supp:S31}\suppdoc{S31}{S31-LOW729a-residue-bridge}{LOW729}{Signed-residue bridge kernel}
\phantomsection\label{supp:S32}\suppdoc{S32}{S32-LOW729-adaptive-middle}{LOW729}{Radius-adaptive endpoint kernel}
\phantomsection\label{supp:S33}\suppdoc{S33}{S33-MIDa-middle-overlap}{MID-BASE}{Two-sided overlap}
\phantomsection\label{supp:S34}\suppdoc{S34}{S34-MIDBASE-proof}{MID-BASE}{First-entrance overshoot gain}
\phantomsection\label{supp:S35}\suppdoc{S35}{S35-MIDEXT-extension}{MID-EXT}{Adaptive terminal duration}
\phantomsection\label{supp:S36}\suppdoc{S36}{S36-GAP-proof}{GAP}{Auxiliary Bernoulli draws}
\phantomsection\label{supp:S37}\suppdoc{S37}{S37-GAP-gap}{GAP}{Closing the residual strip}
\else
\section{Archived component manuscripts}\label{app:supp}
This version omits the reproduced manuscripts. They are reproduced, together with the text of this paper, in the full version, which is in the folder \texttt{supplement} of the repository (see \hyperref[sec:availability]{Data and code availability}); the original files are also in the reproducibility archive. Table~\ref{tab:supp} lists them with their digests.
\phantomsection\label{supp:S01}\phantomsection\label{supp:S02}\phantomsection\label{supp:S03}\phantomsection\label{supp:S04}\phantomsection\label{supp:S05}\phantomsection\label{supp:S06}\phantomsection\label{supp:S07}\phantomsection\label{supp:S08}\phantomsection\label{supp:S09}\phantomsection\label{supp:S10}\phantomsection\label{supp:S11}\phantomsection\label{supp:S12}\phantomsection\label{supp:S13}\phantomsection\label{supp:S14}\phantomsection\label{supp:S15}\phantomsection\label{supp:S16}\phantomsection\label{supp:S17}\phantomsection\label{supp:S18}\phantomsection\label{supp:S19}\phantomsection\label{supp:S20}\phantomsection\label{supp:S21}\phantomsection\label{supp:S22}\phantomsection\label{supp:S23}\phantomsection\label{supp:S24}\phantomsection\label{supp:S25}\phantomsection\label{supp:S26}\phantomsection\label{supp:S27}\phantomsection\label{supp:S28}\phantomsection\label{supp:S29}\phantomsection\label{supp:S30}\phantomsection\label{supp:S31}\phantomsection\label{supp:S32}\phantomsection\label{supp:S33}\phantomsection\label{supp:S34}\phantomsection\label{supp:S35}\phantomsection\label{supp:S36}\phantomsection\label{supp:S37}
\fi

\end{document}